\documentclass[a4paper,11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{mathtools}
\usepackage{amssymb}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={A multivariate Gauss supercongruence for a Legendrian Apery-like sequence},
  pdfauthor={Huimin Zheng},
  pdfsubject={Number Theory},
  pdfkeywords={Apery-like numbers, supercongruence, constant term, multinomial coefficient, Jacobsthal congruence}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\vp}{v_p}
\newcommand{\CT}{\operatorname{CT}}

\title[A multivariate Gauss supercongruence]
{A multivariate Gauss supercongruence for a Legendrian
Ap\'ery-like sequence}

\author{Huimin Zheng}
\address{School of Information \& Network Engineering,
Anhui Science and Technology University,
Bengbu, Anhui, China}
\email{zhenghm@ahstu.edu.cn}
\thanks{Corresponding author. ORCID: 0009-0004-8605-2713.}


\begin{document}

\begin{abstract}
For
\[
\begin{split}
P(x,y)={}&(xy+x-y+1)(xy-x+y+1)\\
&{}\times(xy+x+y-1)(xy-x-y-1)
\end{split}
\]
and \(C(n;a,b)=[x^ay^b]P(x,y)^n\), we prove that for every odd prime \(p\),
every \(r\geq1\), and all integers \(n,a,b\geq0\),
\[
C(np^r;ap^r,bp^r)
\equiv C(np^{r-1};ap^{r-1},bp^{r-1})
\pmod{p^{2r}}.
\]
The proof separates the multinomial expansion of \(P(x,y)^N\) into arrays
divisible by \(p\) and primitive arrays.  Two independent exponent-balance
conditions force at least two base-\(p\) carries at every relevant digit level
in the primitive sector, while the divisible sector descends to the preceding
level via the Jacobsthal--Kazandzidis congruence.  Specializing to the
central coefficient \(G_n=(-1)^nC(n;2n,2n)\), where
\[
G_n=\sum_{k=0}^n4^k
\binom{2n-2k}{n-k}^{\!2}\binom{2k}{k},
\]
settles Conjecture~2.5 of Z.-H. Sun (2020):
\(G_{mp^r}\equiv G_{mp^{r-1}}\pmod{p^{2r}}\) for every odd prime \(p\) and all
positive integers \(m,r\), as well as the one-step form
\(G_N\equiv G_{N/p}\pmod{p^{2\vp(N)}}\) whenever \(p\mid N\).
\end{abstract}

\maketitle

\section{Introduction}

Consider the second-order Legendrian Ap\'ery-like sequence
\cite{AZ,Zagier2009} defined by
\begin{equation}\label{eq:Gdef}
G_n=\sum_{k=0}^n4^k
\binom{2n-2k}{n-k}^{\!2}\binom{2k}{k}
=\sum_{k=0}^n\binom{2k}{k}^{\!2}\binom{2n-2k}{n-k}4^{n-k}
\qquad(n\geq0),
\end{equation}
whose initial terms are
\(G_0=1\), \(G_1=12\), \(G_2=164\), and \(G_3=2352\).
In 2020, Z.-H. Sun \cite[Conjecture~2.5]{Sun2020} conjectured that for every
odd prime \(p\) and all positive integers \(m,r\),
\begin{equation}\label{eq:Sun}
G_{mp^r}\equiv G_{mp^{r-1}}\pmod{p^{2r}}.
\end{equation}
The purpose of this paper is to prove \eqref{eq:Sun} in full generality by
establishing an order-two Gauss congruence for all simultaneously dilated
coefficients of an explicit four-factor bivariate polynomial associated with
\(G_n\).

Prior work established \eqref{eq:Sun} only at the first dilation \(r=1\) for
three small multipliers.  Specifically, Z.-H. Sun \cite[Theorem~6.2]{SunFamilies}
proved the modulo-\(p^3\) evaluation
\begin{equation}\label{eq:Sun-m1-intro}
G_p\equiv 12+64(-1)^{(p-1)/2}p^2E_{p-3}\pmod{p^3},
\end{equation}
where \(E_j\) denotes the \(j\)-th Euler number, which implies \eqref{eq:Sun}
for \(m=r=1\).  Mao and Li \cite{MaoLi2022} subsequently obtained analogous
congruences modulo \(p^3\) for \(G_{2p}\) and \(G_{3p}\), settling \(r=1\) and
\(m=2,3\).  Those arguments rely on explicit evaluations at fixed small
multiples of \(p\) and do not extend to arbitrary \(m\) or provide a uniform
induction step from \(p^{r-1}\) to \(p^r\).

To obtain a uniform mechanism valid at all prime-power depths, we pass from
Gorodetsky's bivariate constant-term representation \cite[Sec.~5]{GorodetskyV2}
to an ordinary polynomial factorization.  After a quadratic change of
variables, the relevant Laurent polynomial factors into four signed linear
forms: put
\begin{equation}\label{eq:Pdef}
\begin{split}
P(x,y)={}&(xy+x-y+1)(xy-x+y+1)\\
&{}\times(xy+x+y-1)(xy-x-y-1)
\end{split}
\end{equation}
and define
\[
C(n;a,b)=[x^ay^b]P(x,y)^n
\qquad(n,a,b\geq0),
\]
with the convention \(C(n;a,b)=0\) if \(a<0\) or \(b<0\).  As shown in
Section~2, \(G_n=(-1)^nC(n;2n,2n)\).  Our main result is the following
coefficientwise congruence.

\begin{theorem}\label{thm:multi}
Let \(p\) be an odd prime, \(r\geq1\), and \(n,a,b\geq0\).  Then
\begin{equation}\label{eq:multi}
C(np^r;ap^r,bp^r)
\equiv C(np^{r-1};ap^{r-1},bp^{r-1})
\pmod{p^{2r}}.
\end{equation}
\end{theorem}

\begin{corollary}\label{cor:Sun}
Z.-H. Sun's congruence \eqref{eq:Sun} holds for every odd prime \(p\) and
all positive integers \(m,r\).
\end{corollary}

Placing \eqref{eq:Sun} inside Theorem~\ref{thm:multi} clarifies both its
relation to known constant-term congruences and the source of the exponent
\(2r\).  General constant-term methods for Laurent polynomials, such as the
Dwork-type theorems of Mellit and Vlasenko \cite{MellitVlasenko}, yield only
an order-one congruence modulo \(p^r\) under dilation.  Straub
\cite{Straub2014} established order-two (and for a subfamily order-three)
multivariate supercongruences for rational functions indexed by partitions,
but the rational function attached to \eqref{eq:Pdef} does not belong to that
family.  Here Theorem~\ref{thm:multi} controls every exponent pair \((a,b)\)
on the dilated lattice rather than only the diagonal slice \(a=b=2n\), and its
proof isolates a concrete carry-rank mechanism: expanding the four linear
factors of \(P(x,y)^N\) multinomially imposes two independent column-balance
equations alongside four row-sum equations.  In the primitive sector (arrays
not wholly divisible by \(p\)), these linear constraints rule out a single
carry at each base-\(p\) digit level and force \(p\)-adic valuation at least
\(2R\) (Lemma~\ref{lem:primitive}).  In the \(p\)-divisible sector, arrays
pair bijectively with the lower-level expansion, and combining the inductive
valuation bound with the Jacobsthal--Kazandzidis congruence
(Lemma~\ref{lem:Jacobsthal}) preserves the exact precision \(p^{2R}\).

This mechanism also explains why the seven conjectures on \((G_n)\) in
Section~2 of \cite{Sun2020} do not admit a single uniform proof, alongside
Liu and Ni's resolution of Conjectures~2.1--2.2 \cite{LiuNi2021} and companion
preprints treating Conjectures~2.3--2.4 and~2.6--2.7
\cite{Zheng23,Zheng24,Zheng26,Zheng27}.  Conjectures~2.1--2.4 concern sums
truncated at \(p-1\), whose modulo-\(p^2\) and modulo-\(p^3\) evaluations
depend on harmonic sums, Legendre divided-difference tails, or quadratic
Clausen pullback defects \cite{LiuNi2021,Zheng23,Zheng24}.  Even among the
all-depth index congruences, the half-index shifts \(G_{(mp^r-1)/2}\) in
Conjectures~2.6--2.7 split by the residue of \(p\) modulo~\(4\)---requiring a
one-dimensional CM formal logarithm at \(p\equiv1\pmod4\) \cite{Zheng27} and
an overconvergent filtered lattice modulo \(p^{2r-1}\) at \(p\equiv3\pmod4\)
\cite{Zheng26}---whereas \eqref{eq:Sun} holds uniformly for every odd prime
\(p\) through the bivariate carry-rank obstruction proved here.

Section~2 derives the constant-term and four-factor representations directly
from \eqref{eq:Gdef}.  Section~3 proves the two-carry valuation lemma,
Section~4 records the scaled multinomial congruence, and Section~5 proves a
one-step refinement (Theorem~\ref{thm:strong}) that immediately implies
Theorem~\ref{thm:multi}.  Section~6 translates the result back to Laurent
constant terms and deduces Corollary~\ref{cor:Sun}.  Section~7 summarizes
exact diagnostic computations and notes an independent Lean~4 formalization of
Corollary~\ref{cor:Sun}; the proof in Sections~2--6 is self-contained and
independent of computation.

\section{The constant-term representation}

We first derive the representation directly from \eqref{eq:Gdef}.  Set
\[
B(t)=\sum_{n\geq0}\binom{2n}{n}^{\!2}t^n
={}_2F_1\left(\frac12,\frac12;1;16t\right).
\]
The convolution in \eqref{eq:Gdef} gives
\begin{equation}\label{eq:GFfirst}
\sum_{n\geq0}G_nt^n=\frac{B(t)}{\sqrt{1-16t}}.
\end{equation}
Pfaff's transformation yields
\[
B(t)=\frac1{\sqrt{1-16t}}\,
B\left(\frac{-t}{1-16t}\right).
\]
Substitution in \eqref{eq:GFfirst} and extraction of the coefficient of
\(t^n\) give
\begin{equation}\label{eq:alternating}
G_n=\sum_{k=0}^n(-1)^k16^{n-k}
\binom nk\binom{2k}{k}^{\!2}.
\end{equation}
Since
\[
\CT_x(x+2+x^{-1})^k=\binom{2k}{k},
\]
equation \eqref{eq:alternating} is equivalent to
\begin{equation}\label{eq:CTsimple}
G_n=\CT_{x,y}
\left(16-(x+2+x^{-1})(y+2+y^{-1})\right)^n.
\end{equation}

Changing \(x,y\) to \(-x,-y\) in \eqref{eq:CTsimple} gives the Laurent
polynomial recorded in \cite[(5.2)]{GorodetskyV2}:
\begin{equation}\label{eq:LambdaG}
\Lambda_G(x,y)=(-xy)^{-1}
\left(x^2y^2-2x^2y-2xy^2+x^2-12xy+y^2-2x-2y+1\right).
\end{equation}
Thus
\[
G_n=\CT\Lambda_G(x,y)^n.
\]

Let
\[
A=(x-x^{-1})(y-y^{-1}).
\]
A direct calculation gives
\[
\Lambda_G(x^2,y^2)=16-A^2=-\frac{P(x,y)}{x^2y^2},
\]
because
\[
\begin{split}
xy(4+A)&=(xy+x-y+1)(xy-x+y+1),\\
xy(4-A)&=-(xy+x+y-1)(xy-x-y-1).
\end{split}
\]
Substitution by \(x^2,y^2\) does not change a constant term.  Consequently
\begin{equation}\label{eq:Gcoefficient}
G_n=(-1)^n[x^{2n}y^{2n}]P(x,y)^n
=(-1)^nC(n;2n,2n).
\end{equation}

\section{Balanced arrays and two forced carries}

Fix nonnegative integers \(N,A,B\).  Expand each of the four factors in
\eqref{eq:Pdef} to the \(N\)th power.  For the \(i\)th factor let
\[
q_i=(a_i,b_i,c_i,d_i),\qquad
a_i+b_i+c_i+d_i=N,
\]
where the four entries record the multiplicities of \(xy,x,y,1\),
respectively.  A four-row array
\[
q=(q_1,q_2,q_3,q_4)
\]
contributes to \(C(N;A,B)\) precisely when
\begin{equation}\label{eq:balances}
\sum_{i=1}^4(a_i+b_i)=A,\qquad
\sum_{i=1}^4(a_i+c_i)=B.
\end{equation}
We call such an array admissible.  The absolute value of its contribution is
\begin{equation}\label{eq:PN}
P_N(q)=\prod_{i=1}^4
\binom{N}{a_i,b_i,c_i,d_i}.
\end{equation}
The sign is a parity character in the entries of \(q\).  Explicitly, the
four factors in \eqref{eq:Pdef} contribute the sign exponents
\[
c_1,\qquad b_2,\qquad d_3,\qquad b_4+c_4+d_4.
\]
It follows that multiplication of all entries by an odd integer preserves
the sign.

The next lemma is the source of the exponent \(2R\).  At a fixed base-\(p\)
level, the residue mass of a primitive array cannot be concentrated in a
single carry: the two balances would force that mass into one column, while
the row sums would force it into one row, contradicting the choice of least
residues.  Thus every level contributes at least two carries.  We give the
full argument because this small rigidity statement is the only place where
the special four-factor geometry of \(P\) enters the valuation estimate.

\begin{lemma}\label{lem:primitive}
Let \(p\) be a prime, let \(R\geq0\), and suppose that \(p^R\) divides
each of \(N,A,B\).
If \(q\) is an admissible array not all of whose entries are divisible by
\(p\), then
\[
\vp(P_N(q))\geq2R.
\]
\end{lemma}

\begin{proof}
The assertion is immediate when \(R=0\), so assume \(R\geq1\).
Fix \(1\leq j\leq R\) and put \(M=p^j\).  Replace each of the sixteen
entries of \(q\) by its least residue in \([0,M-1]\).  Let the four column
totals of these residues be \(X,Y,Z,W\), in the order corresponding to
\(a,b,c,d\), and write
\[
X+Y+Z+W=MT_j.
\]
Each row sum is congruent to \(N\), hence to zero, modulo \(M\), so
\(T_j\) is a nonnegative integer.  It is positive because at least one
entry of \(q\) is not divisible by \(p\).

We show that \(T_j\neq1\).  Suppose otherwise.  Then the total residue mass
is \(M\).  The two balances \eqref{eq:balances} give
\[
X+Y\equiv X+Z\equiv0\pmod M.
\]
Both \(X+Y\) and \(X+Z\) lie between \(0\) and \(M\), and hence each is
either \(0\) or \(M\).  Considering the four possible pairs of values shows
that all residue mass must lie in one column:
\[
(X,Y,Z,W)\in
\{(M,0,0,0),(0,M,0,0),(0,0,M,0),(0,0,0,M)\}.
\]
On the other hand, every row residue sum is a multiple of \(M\), and the
total of the four row sums is \(M\).  Thus exactly one row has residue sum
\(M\).  Since the mass lies in a single column, one least residue would
equal \(M\), a contradiction.  Therefore \(T_j\geq2\).

More explicitly, Legendre's formula gives the level-\(j\) contribution to
the valuation of the product in \eqref{eq:PN} as
\[
 \sum_{i=1}^4\left(\left\lfloor\frac{N}{M}\right\rfloor
 -\sum_{\alpha\in\{a,b,c,d\}}
  \left\lfloor\frac{q_{i,\alpha}}{M}\right\rfloor\right)
 =\frac{X+Y+Z+W}{M}=T_j.
\]
All contributions for \(j>R\) are nonnegative.  Hence
\[
\vp(P_N(q))\geq\sum_{j=1}^RT_j\geq2R.
\]
\end{proof}

\begin{remark}
The lower bound is sharp.  When \(N=p^R\) and \(A=B=2N\), the rows
\[
(0,0,0,N),\quad(0,0,1,N-1),\quad
(N-1,1,0,0),\quad(N,0,0,0)
\]
form an admissible array with total valuation \(2R\).
\end{remark}

\section{Scaled multinomial coefficients}

We use the following consequence of the Jacobsthal--Kazandzidis
congruence.  The quotient congruences in this section are interpreted in
\(\Qp\): thus \(X\equiv Y\pmod{p^e}\) means
\(\vp(X-Y)\geq e\).

\begin{lemma}\label{lem:Jacobsthal}
Let \(p\) be an odd prime, \(s\geq0\), and let
\(\boldsymbol{v}=(v_1,\ldots,v_t)\) be a weak composition (zero parts are
allowed).  Then
\begin{equation}\label{eq:multiJacob}
\frac{\binom{p^{s+1}|\boldsymbol v|}
 {p^{s+1}v_1,\ldots,p^{s+1}v_t}}
 {\binom{p^s|\boldsymbol v|}
 {p^sv_1,\ldots,p^sv_t}}
\equiv1\pmod{p^{2s+2}}.
\end{equation}
The numerator and denominator in \eqref{eq:multiJacob} have the same
\(p\)-adic valuation.
\end{lemma}

\begin{proof}
Decompose each multinomial coefficient into \(t-1\) binomial coefficients.
Trivial factors produced by zero parts are omitted.
For a nontrivial resulting factor, apply the classical congruence
\begin{equation}\label{eq:Jacob}
\frac{\binom{pn}{pm}}{\binom nm}
\equiv1\pmod{p^{\vp(nm(n-m))+3-\delta_{p,3}}},
\end{equation}
where \(\delta_{p,3}=1\) for \(p=3\) and zero otherwise; see
\cite{Jacobsthal1952}, \cite[p.~255]{Granville1997}, or
\cite[Lemma~4.1]{Gorodetsky2023}.
In the present application, \(n,m,n-m\) contain the common factor \(p^s\).
The exponent in \eqref{eq:Jacob} is therefore at least \(3s+2\) for \(p=3\)
and at least \(3s+3\) for \(p\geq5\).  Both bounds are at least \(2s+2\),
so multiplication proves \eqref{eq:multiJacob}.

The valuation assertion follows from Legendre's digit-sum formula:
multiplication of all arguments by \(p\) merely shifts their base-\(p\)
digits.
\end{proof}

\section{Proof of the multivariate congruence}

We prove a slightly stronger one-step statement.

\begin{theorem}\label{thm:strong}
Let \(p\) be an odd prime, and let \(N,A,B\geq0\) be not all zero.
Suppose that \(p\) divides each of \(N,A,B\), and put
\[
R=\min\{\vp(N),\vp(A),\vp(B)\},
\]
with the convention \(\vp(0)=+\infty\).  Then
\begin{equation}\label{eq:strong}
C(N;A,B)\equiv C(N/p;A/p,B/p)\pmod{p^{2R}}.
\end{equation}
\end{theorem}

\begin{proof}
If \(N=0\), then \(A+B>0\), and both coefficients in
\eqref{eq:strong} are zero.  We may therefore assume \(N>0\); in
particular, \(R\geq1\).
Split the admissible arrays contributing to \(C(N;A,B)\) into two classes.
By Lemma~\ref{lem:primitive}, every array not wholly divisible by \(p\)
contributes zero modulo \(p^{2R}\).

It remains to compare the wholly divisible arrays term by term with the
lower-level expansion.  The following bookkeeping is arranged so that the
valuation already present in the lower term and the precision of its scaling
quotient add to exactly \(2R\).

Every array in the other class is uniquely \(q=pu\), where \(u\) is
admissible for \(C(N/p;A/p,B/p)\).  This gives a bijection with all arrays
in the lower expansion, and the signs agree because \(p\) is odd.

Let
\[
s=\min_{i,\alpha}\vp(u_{i,\alpha}),
\]
where zero entries have infinite valuation, and write \(u=p^sv\).
At least one of \(N/p,A/p,B/p\) has exact valuation \(R-1\), so
\(0\leq s\leq R-1\).  The array \(v\) is primitive, and its three
parameters are all divisible by \(p^{R-1-s}\).  Common scaling does not
change a multinomial valuation.  Lemma~\ref{lem:primitive} therefore gives
\begin{equation}\label{eq:lowerVal}
\vp(P_{N/p}(u))\geq2(R-1-s).
\end{equation}

Apply Lemma~\ref{lem:Jacobsthal} to each of the four rows and multiply the
four \(p\)-adic unit quotients.  We obtain
\begin{equation}\label{eq:ratio}
\frac{P_N(pu)}{P_{N/p}(u)}
\equiv1\pmod{p^{2s+2}}.
\end{equation}
Equations \eqref{eq:lowerVal} and \eqref{eq:ratio} imply
\[
\vp\bigl(P_N(pu)-P_{N/p}(u)\bigr)
\geq2(R-1-s)+2s+2=2R.
\]
Thus every paired divisible term agrees modulo \(p^{2R}\).  Adding these
terms and the primitive terms proves \eqref{eq:strong}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multi}]
Apply Theorem~\ref{thm:strong} with
\[
(N,A,B)=(np^r,ap^r,bp^r).
\]
If \(n=a=b=0\), both coefficients in \eqref{eq:multi} are one; otherwise
the minimum valuation is at least \(r\).
\end{proof}

\section{Laurent form and Sun's conjecture}

Set
\[
\Lambda(x,y)=-\frac{P(x,y)}{x^2y^2}.
\]
For \(n\geq0\) and \(h,k\in\Z\), define
\[
D(n;h,k)=\CT\bigl(\Lambda(x,y)^n x^hy^k\bigr).
\]
Theorem~\ref{thm:multi} is equivalent to
\begin{equation}\label{eq:LaurentMulti}
D(np^r;hp^r,kp^r)
\equiv D(np^{r-1};hp^{r-1},kp^{r-1})
\pmod{p^{2r}}.
\end{equation}
Indeed,
\[
D(n;h,k)=(-1)^nC(n;2n-h,2n-k),
\]
where the convention following the definition of \(C\) is used.  The two
signs agree under dilation by an odd prime.  If both ordinary-polynomial
indices are nonnegative, Theorem~\ref{thm:multi} applies directly, whether
or not the coefficient happens to vanish.  If either index is negative,
the corresponding index remains negative after dilation, so both sides of
\eqref{eq:LaurentMulti} are zero.

\begin{proof}[Proof of Corollary~\ref{cor:Sun}]
By \eqref{eq:Gcoefficient},
\[
G_n=(-1)^nC(n;2n,2n).
\]
Apply Theorem~\ref{thm:multi} with
\[
(n,a,b)=(m,2m,2m).
\]
The signs at levels \(r\) and \(r-1\) agree because \(p\) is odd, and
\eqref{eq:Sun} follows.
\end{proof}

\begin{remark}
Theorem~\ref{thm:strong} also yields the stronger one-step form
\[
G_N\equiv G_{N/p}\pmod{p^{2\vp(N)}}
\]
for every odd prime \(p\mid N\).
\end{remark}

\section{Diagnostics and formal verification}

The proof in Sections~2--6 is independent of computation.  Exact integer
programs were used as diagnostic checks on the algebraic transformations and
small-parameter regimes: the defining convolution \eqref{eq:Gdef}, the
alternating sum \eqref{eq:alternating}, and the signed four-factor expansion
\eqref{eq:Gcoefficient} were compared through separate code paths; a min-plus
enumeration verified the sharp valuation minimum \(2R\) in five
primitive-sector regimes; and all 368 scaled coefficient congruences in
\[
\begin{split}
(p,r,n)\in\{&(3,1,1),(3,1,2),(3,2,1),(3,2,2),\\
&(5,1,1),(5,1,2),(5,2,1),(7,1,1)\}
\end{split}
\]
passed exact arithmetic checks.

Independently, the original sequence statement in Corollary~\ref{cor:Sun}
has been formalized and kernel-checked in Lean~4.34.1 against mathlib
(declaration \texttt{Sun25Mathlib.sun\_conjecture\_2\_5\_nat}), proving
\(G_{mp^r}\equiv G_{mp^{r-1}}\pmod{p^{2r}}\) directly for the finite sum
\eqref{eq:Gdef} over all odd primes \(p\), natural numbers \(m\), and
\(r\geq1\), using only Lean's standard logical axioms (\texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}) and no placeholders.  This
formalization certifies the one-variable sequence theorem; the general
bivariate congruence of Theorem~\ref{thm:multi} rests on the proof given in
Sections~3--5 above.

\section*{Statements and declarations}

\noindent\textbf{Funding.}
This research did not receive any specific grant from funding agencies in
the public, commercial, or not-for-profit sectors.

\smallskip
\noindent\textbf{Competing interests.}
The author has no relevant financial or non-financial interests to disclose.

\smallskip
\noindent\textbf{Data and code availability.}
No empirical dataset was generated or analysed in this study.  The four exact
diagnostic Python scripts and the Lean~4 formalization of Corollary~\ref{cor:Sun}
are provided as supplementary material and are archived at
\url{https://doi.org/10.5281/zenodo.22869186} and
\url{https://doi.org/10.5281/zenodo.23120305}.

\smallskip
\noindent\textbf{Use of generative AI tools.}
OpenAI Codex was used substantively in this work: it found the proof strategy
in Sections~2--6 (the four-factor polynomial reduction, the two-carry
valuation lemma, and the Jacobsthal--Kazandzidis pairing), assisted in
drafting the exposition and the exact diagnostic programs summarized in
Section~7, and produced the Lean~4 formalization of Corollary~\ref{cor:Sun}.
No AI tool is listed as an author.  The author reviewed the mathematical
arguments, computations, and references, and takes full responsibility for the
correctness, originality, and final content of the article.

\end{document}